\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\capac}{cap}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\te}{\widetilde{e}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cP}{\mathcal{P}}

\title[The line-sum $n-1$ case of Minc's Conjecture 24]{The line-sum \texorpdfstring{$n-1$}{n-1} case of Minc's Conjecture 24}

\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}

\subjclass[2020]{15A15, 15B36, 15B51, 05A05}
\keywords{permanent, integer matrix, doubly stochastic matrix, derangement, Minc's conjectures}

\begin{document}

\begin{abstract}
We prove that every $n\times n$ matrix of nonnegative integers whose rows and columns
all sum to $n-1$ has permanent at least the derangement number
$D_n=n!\sum_{j=0}^{n}(-1)^j/j!$, with equality exactly for the $(0,1)$-matrices $J-\Pi$,
where $J$ is the all-ones matrix and $\Pi$ is a permutation matrix. This settles the case
$k=n-1$ of Minc's Conjecture 24, which asserts that among nonnegative integer matrices
with all line sums $k$ the minimum permanent is attained by a $(0,1)$-matrix.
The proof expands the permanent of the doubly stochastic matrix $U/(n-1)$ about $J/n$ and
measures the distance of $U$ from the $(0,1)$-matrices by the even integer
$V=\sum u_{ij}(u_{ij}-1)$. A capacity inequality for stable polynomials bounds $V$, the terms
of degree at most four are evaluated exactly, and the terms of higher degree are controlled
by the sharp polarization constant of the elementary symmetric polynomials on centered
vectors. For $n\ge200$ the argument is carried out by hand: three successive applications of
the comparison give $V<2$, hence $V=0$. For $12\le n\le199$ the same comparison is verified in
exact rational arithmetic on $1{,}279$ cells, and the orders $n\le11$ are treated separately.
The theorem has been formally verified in the Lean 4 proof assistant.
\end{abstract}

\maketitle

\section{Introduction}

The permanent of an $n\times n$ matrix $A=(a_{ij})$ is
\[
\per A=\sum_{\pi}\prod_{i=1}^{n}a_{i\pi(i)},
\]
where $\pi$ runs over the permutations of $\{1,\dots,n\}$; see \cite{Min78} for background.
For integers $1\le k\le n$ let $\Lambda(n,k)$ be the set of $n\times n$ $(0,1)$-matrices with
all row and column sums equal to $k$, and let $Z(n,k)$ be the set of $n\times n$ matrices of
nonnegative integers with all row and column sums equal to $k$. In graph terms,
$\Lambda(n,k)$ is the set of $k$-regular bipartite graphs on $n+n$ vertices, $Z(n,k)$ allows
multiple edges, and the permanent counts perfect matchings.

\begin{conjecture}[Minc \cite{Min83}; Conjecture 24 in \cite{CW05}]
For all $1\le k\le n$, the permanent attains its minimum over $Z(n,k)$ at a $(0,1)$-matrix:
\[
\min\{\per A: A\in Z(n,k)\}=\min\{\per A: A\in\Lambda(n,k)\}.
\]
\end{conjecture}

Integrality is essential. Every nonnegative real matrix with all line sums $k$ has permanent
at least $n!(k/n)^n$, with equality only for $(k/n)J$, by the theorem of Egorychev and
Falikman \cite{Ego81,Fal81}. So for $k<n$ the minimum over real matrices lies strictly below
the minimum over $\Lambda(n,k)$.

\subsection*{What was known}
The cases $k=1$, $k=2$ and $k=n$ are elementary. Schrijver \cite{Sch98} proved that
$\per A\ge\bigl((k-1)^{k-1}/k^{k-2}\bigr)^n$ for every $A\in Z(n,k)$, and Wanless
\cite{Wan06} showed that the minima over $\Lambda(n,k)$ and over $Z(n,k)$ have the same
exponential growth rate in $n$, which confirmed Conjecture 23 of the same list. Neither
result decides the conjecture for any given pair $(n,k)$. The survey of Cheon and Wanless
records no progress on Conjecture 24 \cite{CW05}. A status page maintained by Lavi
\cite{Lav26b} reports computer verification for all $1\le k\le n\le 7$ and for $(n,k)=(8,3)$.

\subsection*{The result}
We settle the case $k=n-1$ for every $n$. Write $D_n$ for the number of derangements of $n$
symbols, so that $D_n=n!\sum_{j=0}^{n}(-1)^j/j!$.

\begin{theorem}\label{thm:main}
Let $n\ge1$ and let $U$ be an $n\times n$ matrix of nonnegative integers with all row and
column sums equal to $n-1$. Then $\per U\ge D_n$. Equality holds if and only if $U$ is a
$(0,1)$-matrix, that is, $U=J-\Pi$ for a permutation matrix $\Pi$, where $J$ is the all-ones
matrix.
\end{theorem}

Every matrix in $\Lambda(n,n-1)$ has the form $J-\Pi$ and has permanent $D_n$. So
Theorem~\ref{thm:main} gives Conjecture 24 for $k=n-1$, and shows that the integer minimizers
are exactly the $(0,1)$-matrices.

\subsection*{Why the case is delicate}
The real matrix $\frac{n-1}{n}J$ has permanent $n!\bigl(\frac{n-1}{n}\bigr)^n$, and $D_n$
exceeds this number only by the factor $1+\frac1{2n}+O(n^{-2})$. A proof must therefore
separate integer matrices from nearly uniform real matrices at relative precision $1/n$.

\subsection*{Method}
We expand the permanent of the doubly stochastic matrix $A=U/(n-1)$ about $J/n$, and we
measure the distance of $U$ from the $(0,1)$-matrices by the even integer
$V=\sum_{i,j}u_{ij}(u_{ij}-1)$. Three estimates are combined. A capacity inequality for
stable polynomials, applied to the lines of largest cost, bounds $V$ and the cost of every
line (Sections~\ref{sec:capacity} and \ref{sec:budget}). The terms of degree at most four in
the expansion are evaluated exactly and bounded below using integrality
(Section~\ref{sec:expansion}). The terms of degree $k\ge5$ are bounded above by means of
the largest absolute value $E_{n,k}$ of the elementary symmetric polynomial $e_k$ on
centered unit vectors, which is also the norm of the polarization of $e_k$ and which we
evaluate exactly (Section~\ref{sec:polar}).

For $n\ge200$ the estimates are combined by hand, in three steps. The a priori bounds give
$\|A-J/n\|_F^2\le4/(n-1)$. With this, the comparison gives $V\le8$. With that, it gives
$V<2$, and therefore $V=0$ (Section~\ref{sec:large}). For $12\le n\le199$ the same comparison
is verified in exact rational arithmetic on $1{,}279$ cells, which cover all $138{,}500$
pairs $(n,V)$ allowed by the capacity inequality (Section~\ref{sec:finite}). Eight of these
cells need a second bound for the terms of high degree, proved in Section~\ref{sec:split}.
For $n\le11$ the estimates are too weak. Orders $n\le8$ follow from the capacity inequality
and a short exhaustive check (Section~\ref{sec:small}), and orders $9$, $10$ and $11$
from a separate finite analysis (Section~\ref{sec:nineeleven}). Theorem~\ref{thm:main} has
been formally verified in Lean 4 with Mathlib; see Section~\ref{sec:remarks}.

\subsection*{Relation to the zero-diagonal problem}
Conjecture 44 of Minc's list \cite{Min87} states that a doubly stochastic matrix with zero
diagonal has permanent at least $D_n/(n-1)^n$, with equality only for $(J-I)/(n-1)$.
Burghduff \cite{Bur95} proved that this matrix is a strict local minimizer, and Lavi
\cite{Lav26a} has announced a proof of the conjecture. If the zero cells of $U$ contain $n$
cells with one in each row and column, then after a column permutation $U/(n-1)$ has zero
diagonal, and that statement would give Theorem~\ref{thm:main} for such $U$. Not every $U$
has this property: the $3\times3$ matrix with rows $(2,0,0)$, $(0,1,1)$, $(0,1,1)$ does not.
Our proof does not use the zero-diagonal theorem and makes no assumption on the zero cells.

We adapt several devices from \cite{Lav26a}: the capacity bound on selected columns, the
centered expansion, the use of real polarization for the terms of high degree, and the
split-tensor estimate of Section~\ref{sec:split}. Each is proved here in full. What is new
is the systematic use of integrality. The quantity $V$ is an even integer; the capacity
inequality becomes a budget for the costs of the heaviest lines
(Section~\ref{sec:budget}); the third and fourth moments have integer floors
(Section~\ref{sec:expansion}); and the spectral norm is bounded from the costs alone
(Section~\ref{sec:split}). For $n\ge200$ this turns the comparison into a contraction that
can only stop at $V=0$.

\section{Notation and outline of the proof}\label{sec:notation}

Throughout, $n\ge3$ and $d=n-1$; further restrictions on $n$ are stated where they are
needed. A \emph{line} of a matrix is a row or a column, $J$ is the all-ones matrix and $I$
the identity. Fix an $n\times n$ matrix $U=(u_{ij})$ of nonnegative integers with all line
sums $d$, and put
\[
A=\frac{U}{d},\qquad P=\frac{J}{n},\qquad Q=I-P,\qquad X=U-J,\qquad B=A-P .
\]
Then $A$ is doubly stochastic. The \emph{cost} of an entry $u$ is $u(u-1)$, the cost of a
line is the sum of the costs of its entries, and
\[
V=\sum_{i,j}u_{ij}(u_{ij}-1)
\]
is the total cost, which is the sum of the row costs and also the sum of the column costs.
All costs are even nonnegative integers. An entry $2$ costs $2$ and an entry $3$ costs $6$.
We write $\|\cdot\|_F$ for the Frobenius norm and $\|\cdot\|_{\op}$ for the spectral norm,
and we put
\[
r=\|B\|_F,\qquad q=\frac dn .
\]

\begin{lemma}\label{lem:identities}
\begin{itemize}
\item[(a)] $X$ has integer entries, all at least $-1$, and all its line sums are $-1$. A line
of $X$ that comes from a line of $U$ of cost $v$ has sum of squares $1+v$.
\item[(b)] $B=(X+P)/d=QXQ/d$. All line sums of $B$ are zero, and every entry of $B$ is at
least $-1/n$.
\item[(c)] A line of $B$ that comes from a line of $U$ of cost $v$ has sum of squares
$(q+v)/d^2$, and $r^2=(d+V)/d^2$.
\item[(d)] $V=0$ if and only if $U=J-\Pi$ for a permutation matrix $\Pi$, and then
$\per U=D_n$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) The line sums of $X$ are $d-n=-1$. On a line, $\sum(u-1)^2=\sum u(u-1)-\sum u+n=v-d+n$.
(b) We have $U/d-J/n=(X+(1-d/n)J)/d=(X+P)/d$. Since the line sums of $X$ are $-1$,
$PX=XP=-P$ and $PXP=-P$, so $QXQ=X+P$. The entries of $B$ are $u_{ij}/d-1/n\ge-1/n$.
(c) On a line, $\sum(x+1/n)^2=(1+v)-2/n+1/n=v+q$, where $x$ runs over the entries of the
line of $X$. Summing over the $n$ rows gives $d^2r^2=nq+V=d+V$.
(d) $V=0$ means that all entries are $0$ or $1$. Then every line has exactly one zero, the
zeros form a permutation matrix $\Pi$, and $\per(J-\Pi)$ counts the permutations that avoid
the cells of $\Pi$.
\end{proof}

We also fix the constants
\[
\delta_m=\frac{m!}{m^m},\qquad G(m)=\Bigl(\frac{m-1}{m}\Bigr)^{m-1}\ \ (G(1)=1),\qquad
T=\frac{D_n}{d^{\,n}},\qquad \tau=\frac{T}{\delta_n},
\]
\[
a_k=\frac{n^k}{n(n-1)\cdots(n-k+1)}\quad(0\le k\le n),\qquad \beta=\frac{n}{2d^{3}} .
\]
Thus $\delta_m=G(1)G(2)\cdots G(m)$, and $\per U\le D_n$ means $\per A\le T$.

For $n=1$ the only matrix is $(0)$, with permanent $0=D_1$, and for $n=2$ every matrix in
$Z(2,1)$ is a permutation matrix, with permanent $1=D_2$. By Lemma~\ref{lem:identities}(d),
Theorem~\ref{thm:main} is therefore equivalent to the following statement.

\begin{theorem}\label{thm:strict}
Let $n\ge3$ and $V\ge2$. Then $\per A>T$.
\end{theorem}

We call $U$ a \emph{competitor} if $V\ge2$ and $\per A\le T$. The task is to show that there
are no competitors.

\subsection*{Outline}
Section~\ref{sec:capacity} bounds $\per A$ from below in terms of any chosen set of parallel
lines. With integrality this limits the cost carried by the $k$ heaviest lines of a
competitor, and so $V$ itself (Section~\ref{sec:budget}). Section~\ref{sec:expansion} expands
$\per A/\delta_n$ about $P$ into terms $H_k$ of degree $k$ in $B$ and bounds $H_3$ and $H_4$
from below. Section~\ref{sec:polar} bounds $|H_k|$ from above for every $k$. In
Section~\ref{sec:large} these bounds are combined for $n\ge200$. Section~\ref{sec:split}
gives a second upper bound for $|H_k|$, and Section~\ref{sec:finite} treats
$12\le n\le199$. Sections~\ref{sec:small} and \ref{sec:nineeleven} treat $n\le11$.

\section{A capacity lower bound on selected lines}\label{sec:capacity}

\begin{proposition}\label{prop:capacity}
Let $A=(a_{ij})$ be an $n\times n$ doubly stochastic matrix and let $K$ be a set of $k<n$
columns. Then
\begin{equation}\label{eq:capacity}
\per A\ \ge\ \delta_{n-k}\prod_{j\in K}\ \prod_{i=1}^{n}(1-a_{ij})^{\,1-a_{ij}},
\end{equation}
with the convention $0^0=1$. By transposition the same holds for a set of $k$ rows.
\end{proposition}

For empty $K$ this is the van der Waerden bound $\per A\ge\delta_n$, in the form proved by
Gurvits \cite{Gur08,LS10}. The selected-column device is adapted from Lavi \cite{Lav26a}. We
give a complete proof.

A polynomial with real coefficients is \emph{stable} if it has no zero whose coordinates all
lie in the open upper half-plane. We use the following standard facts \cite{BB09,Wag11}. A
product of stable polynomials is stable. Setting two variables equal preserves stability. A
partial derivative of a stable polynomial, and its specialization at a real value of one
variable, are each stable or identically zero.

For a polynomial $p$ with nonnegative coefficients and exponents $\gamma_i\ge0$, the
\emph{capacity} of $p$ at $\gamma$ is
$\capac_\gamma(p)=\inf_{x>0}p(x)/\prod_i x_i^{\gamma_i}$.

\begin{lemma}[Eliminating a pair of variables]\label{lem:pair}
Let $p$ be a stable polynomial with nonnegative coefficients and of degree at most one in each
of the variables $z$ and $w$. Let $p^{*}$ be the coefficient of $s$ in $p$ after the
substitution $z=w=s$. Fix $0<b<1$ and exponents on the other variables. Then $p^{*}$ is stable
or zero, and
\[
\capac(p^{*})\ \ge\ b^{\,b}(1-b)^{1-b}\,\capac(p),
\]
where $p$ carries the exponent $b$ on $z$ and $1-b$ on $w$.
\end{lemma}

\begin{proof}
$p^{*}$ is the derivative at $s=0$ of $p(s,s)$, so it is stable or zero. Fix positive values
of the other variables and write $p=c_{00}+c_{10}z+c_{01}w+c_{11}zw$. Stability gives
$c_{10}c_{01}\ge c_{00}c_{11}$. Indeed, for $z$ in the upper half-plane the zero
$w=-(c_{00}+c_{10}z)/(c_{01}+c_{11}z)$ has imaginary part
$-(c_{10}c_{01}-c_{00}c_{11})\operatorname{Im}z/|c_{01}+c_{11}z|^2$, which cannot be positive.
Put $z=\lambda w$ and minimize over $w>0$:
\begin{align*}
\inf_{z,w>0}\frac{p}{z^{b}w^{1-b}}
&=\inf_{\lambda>0}\frac{c_{10}\lambda+c_{01}+2\sqrt{c_{00}c_{11}\lambda}}{\lambda^{b}}
\le\inf_{\lambda>0}\frac{(\sqrt{c_{10}\lambda}+\sqrt{c_{01}})^{2}}{\lambda^{b}}\\
&=\frac{c_{10}^{\,b}c_{01}^{\,1-b}}{\bigl(b^{b}(1-b)^{1-b}\bigr)^{2}}
\le\frac{c_{10}+c_{01}}{b^{b}(1-b)^{1-b}} .
\end{align*}
The last equality is a minimization in $\sqrt\lambda$, and the last inequality is the
weighted arithmetic--geometric mean inequality. Since $p^{*}=c_{10}+c_{01}$ at the chosen
values, dividing by the monomial in the other variables and taking the infimum gives the
claim.
\end{proof}

\begin{lemma}[Gurvits \cite{Gur08}]\label{lem:gurvits}
Let $p$ be a stable homogeneous polynomial of degree $m$ in $m$ variables with nonnegative
coefficients. Then the coefficient of $x_1x_2\cdots x_m$ in $p$ is at least $\delta_m$ times
the capacity of $p$ at the exponents $(1,\dots,1)$.
\end{lemma}

\begin{proof}
Fix positive values of $x_1,\dots,x_{m-1}$. As a polynomial in $t=x_m$, $p$ has degree at most
$m$ and only real nonpositive zeros. So $p(t)=c_0\prod_{i=1}^{m}(1+c_it)$ with all $c_i\ge0$,
and $p'(0)=c_0\sum_ic_i$. The arithmetic--geometric mean inequality gives
$p(t)\le c_0\bigl(1+p'(0)t/(mc_0)\bigr)^m$. Minimizing over $t>0$ shows that
$\inf_{t>0}p(t)/t\le p'(0)/G(m)$; this also holds when $c_0=0$. So passing to the coefficient
of $x_m$ keeps at least the fraction $G(m)$ of the capacity. That coefficient is stable, and
homogeneous of degree $m-1$ in $m-1$ variables. Repeating the step gives the factor
$G(m)G(m-1)\cdots G(1)=\delta_m$.
\end{proof}

\begin{remark}\label{rem:degree}
If $p$ has degree at most $s<m$ in the variable $x_m$, the product in the proof has at most
$s$ factors and the same argument gives the factor $G(s)\ge G(m)$ for this step. So at each
step $G(m)$ may be replaced by $G(\min(m,s))$, where $s$ bounds the degree in the variable
that is removed. This refinement is used only in Section~\ref{sec:nineeleven}.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:capacity}]
Assume first that all entries of $A$ are positive. Take variables $x_j$ for $j\notin K$, and
$z_{ij}$, $w_{ij}$ for $1\le i\le n$ and $j\in K$. Let
\[
\Phi=\prod_{i=1}^{n}\Bigl(\sum_{j\notin K}a_{ij}x_j+\sum_{j\in K}a_{ij}z_{ij}\Bigr)\ \cdot\
\prod_{j\in K}\Bigl(\sum_{i=1}^{n}\ \prod_{l\ne i}w_{lj}\Bigr).
\]
Each factor of the first product is a linear form with nonnegative coefficients. Each factor
of the second equals $\bigl(\prod_lw_{lj}\bigr)\bigl(\sum_i1/w_{ij}\bigr)$. None of these
factors vanishes when all variables lie in the upper half-plane, so $\Phi$ is stable. Give the
exponent $1$ to every $x_j$, $a_{ij}$ to $z_{ij}$, and $1-a_{ij}$ to $w_{ij}$. The weighted
arithmetic--geometric mean inequality, with weights $a_{ij}$ along row $i$ in the first
product and along column $j$ in the second, gives
\[
\capac(\Phi)\ \ge\ \prod_{j\in K}\prod_{i=1}^{n}a_{ij}^{-a_{ij}} .
\]
Apply Lemma~\ref{lem:pair} to each pair $(z_{ij},w_{ij})$ with $b=a_{ij}$. The resulting
polynomial $\Psi$ in the variables $x_j$ has capacity at least the product in
\eqref{eq:capacity} at the exponents $(1,\dots,1)$.

To identify $\Psi$, take a monomial of $\Phi$ in which, after the substitutions, every pair
variable occurs exactly once. For each $j\in K$ the second product omits one row $\iota(j)$.
Then row $\iota(j)$ of the first product must select $z_{\iota(j)j}$, and no other row may
select a variable of column $j$. So $\iota$ is an injection from $K$ into the rows, and
\[
\Psi(x)=\sum_{\iota}\ \prod_{j\in K}a_{\iota(j)j}\ \prod_{i\notin\iota(K)}\ \sum_{j\notin K}a_{ij}x_j .
\]
$\Psi$ is stable and homogeneous of degree $n-k$ in $n-k$ variables. By Laplace expansion
along the columns in $K$, the coefficient of $\prod_{j\notin K}x_j$ in $\Psi$ is $\per A$.
Lemma~\ref{lem:gurvits} now gives \eqref{eq:capacity}. For a general doubly stochastic $A$,
apply \eqref{eq:capacity} to $(1-\varepsilon)A+\varepsilon P$ and let $\varepsilon\to0$.
\end{proof}

\section{The integer budget}\label{sec:budget}

\begin{proposition}[Integral gain]\label{prop:gain}
Let $u_1,\dots,u_n$ be the entries of a line of $U$, let $v$ be its cost, and put
$b_i=u_i/d$. Then
\begin{equation}\label{eq:gain}
\prod_{i=1}^{n}(1-b_i)^{1-b_i}\ \ge\ G(d)\,e^{\beta v}.
\end{equation}
\end{proposition}

\begin{proof}
For $0\le x\le1$ we have $(1-x)\log(1-x)=-x+\sum_{h\ge2}x^h/(h(h-1))$, with the value $0$ at
$x=1$. Summing over the line and using $\sum_ib_i=1$,
\[
\sum_{i}(1-b_i)\log(1-b_i)=-1+\sum_{h\ge2}\frac{1}{h(h-1)\,d^{h}}\sum_{i}u_i^{h}.
\]
For a line with $d$ ones and one zero every inner sum equals $d$, and the left side is
$(d-1)\log(1-1/d)=\log G(d)$. In general $\sum_iu_i^h\ge\sum_iu_i=d$, because the $u_i$ are
nonnegative integers. For $h=2$ the excess $\sum_iu_i^2-d$ equals $v$. For $h=3$ the excess is
$\sum_iu_i(u_i-1)(u_i+1)\ge3v$, because $u(u-1)(u-2)\ge0$ for every nonnegative integer $u$.
Hence
\[
\sum_{i}(1-b_i)\log(1-b_i)\ \ge\ \log G(d)+\frac{v}{2d^{2}}+\frac{3v}{6d^{3}}
=\log G(d)+\beta v .\qedhere
\]
\end{proof}

\begin{corollary}[Budget]\label{cor:budget}
Assume $\per A\le T$. Let $K$ be a set of $k<n$ parallel lines of $U$, with costs $v_i$. Then
\begin{equation}\label{eq:budget}
\exp\Bigl(\beta\sum_{i\in K}v_i\Bigr)\ \le\ R_k:=\frac{T}{\delta_{n-k}\,G(d)^{k}} .
\end{equation}
Moreover
\begin{equation}\label{eq:logRk}
\log R_k=\log\tau+\sum_{j=n-k+1}^{n}\bigl(\log G(j)-\log G(d)\bigr).
\end{equation}
\end{corollary}

\begin{proof}
Apply \eqref{eq:capacity} to the lines in $K$, bound each of the $k$ inner products by
\eqref{eq:gain}, and compare with $\per A\le T$. For \eqref{eq:logRk} use $T=\tau\delta_n$
and $\delta_n/\delta_{n-k}=\prod_{j=n-k+1}^{n}G(j)$.
\end{proof}

\begin{corollary}[Caps]\label{cor:caps}
Let $\mathcal K$ be a set of indices $k<n$, and for $k\in\mathcal K$ let $z_k$ be an even
integer such that the $k$ largest row costs, and the $k$ largest column costs, sum to at most
$z_k$. Then
\[
V\ \le\ V_{\max}:=\min_{k\in\mathcal K}\Bigl(z_k+2(n-k)\Bigl\lfloor\frac{z_k}{2k}\Bigr\rfloor\Bigr).
\]
\end{corollary}

\begin{proof}
The $k$-th largest cost is an even integer and is at most $z_k/k$, so it is at most
$2\lfloor z_k/(2k)\rfloor$. Each of the other $n-k$ costs is no larger.
\end{proof}

\section{The centered expansion through degree four}\label{sec:expansion}

For a real $n\times n$ matrix $C$ and $0\le k\le n$ let $\sigma_k(C)$ be the sum of the
permanents of all $k\times k$ submatrices of $C$, with $\sigma_0=1$. Equivalently,
\begin{equation}\label{eq:ordered}
k!\,\sigma_k(C)=\sum_{(i_1,\dots,i_k)}\ \sum_{(j_1,\dots,j_k)}\ \prod_{t=1}^{k}c_{i_tj_t},
\end{equation}
where both sums run over the $k$-tuples of distinct indices. For the matrix $B$ of
Section~\ref{sec:notation} we put
\[
H_k=a_k\,\sigma_k(B)\qquad(0\le k\le n).
\]
The condition that indices are distinct is handled by the following identity, which is used
again in Section~\ref{sec:polar}.

\begin{lemma}\label{lem:distinct}
Let $i_1,\dots,i_k$ be elements of a set. Then
\[
\sum_{\pi\in S_k}\sgn(\pi)\prod_{c}\,\bigl[\,i\text{ is constant on }c\,\bigr]
=\bigl[\,i_1,\dots,i_k\text{ are distinct}\,\bigr],
\]
where $c$ runs over the cycles of $\pi$, and a bracket is $1$ if the statement in it is true
and $0$ otherwise.
\end{lemma}

\begin{proof}
The permutations with a nonzero term are those that preserve the labelling $t\mapsto i_t$.
They form the product of the symmetric groups of the classes of equal labels, and the sum of
the signs over a symmetric group is $1$ if the group is trivial and $0$ otherwise.
\end{proof}

\begin{lemma}[Expansion]\label{lem:expansion}
Let $B$ be a real $n\times n$ matrix with all line sums zero, and let $r=\|B\|_F$. Let $L_R$
be the sum of the squares of the numbers $\sum_jb_{ij}^2$ over the rows $i$, and $L_C$ the
corresponding sum over the columns. Then
\begin{equation}\label{eq:expansion}
\frac{\per(P+B)}{\delta_n}=\sum_{k=0}^{n}a_k\,\sigma_k(B),
\end{equation}
and
\begin{align}
\sigma_1(B)&=0,\qquad \sigma_2(B)=\frac{r^2}{2},\qquad \sigma_3(B)=\frac23\sum_{i,j}b_{ij}^3,
\label{eq:sigma23}\\
\sigma_4(B)&=\frac{r^4}{8}+\frac{\|BB\T\|_F^2}{4}-\frac34\,(L_R+L_C)+\frac32\sum_{i,j}b_{ij}^4 .
\label{eq:sigma4}
\end{align}
\end{lemma}

\begin{proof}
Expand $\per(P+B)=\sum_\pi\prod_i(1/n+b_{i\pi(i)})$ and collect the terms according to the set
of rows in which the factor $b$ is taken. If this set has $k$ elements, the chosen entries
form a partial matching, which is completed by $(n-k)!$ permutations, each with weight
$n^{-(n-k)}$. So $\per(P+B)=\sum_k(n-k)!\,n^{k-n}\sigma_k(B)$, and dividing by $\delta_n$ gives
\eqref{eq:expansion}.

In \eqref{eq:ordered} apply Lemma~\ref{lem:distinct} to the row indices and to the column
indices. This gives
\[
k!\,\sigma_k(B)=\sum_{\pi,\pi'\in S_k}\sgn(\pi)\sgn(\pi')\,N(\pi,\pi'),
\]
where $N(\pi,\pi')$ is the sum of $\prod_tb_{i_tj_t}$ over all $i\in\{1,\dots,n\}^k$ constant
on the cycles of $\pi$ and all $j$ constant on the cycles of $\pi'$. If $\pi$ has a fixed
point $t$, the index $i_t$ is free and occurs in one factor only, so $N(\pi,\pi')=0$ because
the column sums of $B$ vanish. The same holds for $\pi'$. So only permutations without fixed
points contribute.

For $k=1$ there are none. For $k=2$ there is the transposition, and $N=\sum b_{ij}^2=r^2$.
For $k=3$ there are the two $3$-cycles, which are even, and each of the four pairs gives
$N=\sum b_{ij}^3$; so $6\sigma_3=4\sum b_{ij}^3$. For $k=4$ there are six $4$-cycles, which
are odd, and three products of two disjoint transpositions, which are even. Two $4$-cycles
give $N=\sum b_{ij}^4$, in $36$ ways. A $4$-cycle on the rows and a product of two
transpositions on the columns give $N=\sum_i(\sum_jb_{ij}^2)^2=L_R$, in $18$ ways and with
sign $-1$; the symmetric case gives $-18L_C$. Two products of transpositions give
$N=(\sum b_{ij}^2)^2=r^4$ if they are equal ($3$ ways) and
$N=\sum_{i,i'}(\sum_jb_{ij}b_{i'j})^2=\|BB\T\|_F^2$ if they are different ($6$ ways). Hence
$24\sigma_4=36\sum b_{ij}^4-18(L_R+L_C)+3r^4+6\|BB\T\|_F^2$.
\end{proof}

\begin{lemma}[Lower bounds for degrees three and four]\label{lem:floors}
Let $B$ be the matrix of Section~\ref{sec:notation}.
\begin{itemize}
\item[(a)] If every line of $B$ has sum of squares at most $\mu$, then
\begin{equation}\label{eq:floorA}
\sigma_3(B)\ \ge\ -\frac{2r^2}{3n},\qquad \sigma_4(B)\ \ge\ r^2\Bigl(\frac{r^2}{8}-\frac{5\mu}{4}\Bigr).
\end{equation}
\item[(b)] Let $s_2$ be an upper bound for the sum of the squares of the row costs and for
the sum of the squares of the column costs, and put
\begin{gather*}
C_3=\frac{-n+3+(3V-2)/n}{d^3},\qquad
C_4=\frac{n+V-4+(6(n+V)-3)/n^2}{d^4},\\
L=\frac{nq^2+2qV+s_2}{d^4}.
\end{gather*}
Then
\begin{equation}\label{eq:floorB}
\sigma_3(B)\ \ge\ \frac23\,C_3,\qquad \sigma_4(B)\ \ge\ \frac{r^4}{8}-\frac54\,L+\frac32\,C_4 .
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
First, $\|BB\T\|_F^2\ge\sum_i\bigl((BB\T)_{ii}\bigr)^2=L_R$, and
$\|BB\T\|_F^2=\tr(BB\T BB\T)=\|B\T B\|_F^2\ge L_C$. So $\|BB\T\|_F^2\ge(L_R+L_C)/2$ and
\eqref{eq:sigma4} gives
\begin{equation}\label{eq:sigma4low}
\sigma_4(B)\ \ge\ \frac{r^4}{8}-\frac58\,(L_R+L_C)+\frac32\sum_{i,j}b_{ij}^4 .
\end{equation}

(a) Since $b_{ij}\ge-1/n$, we have $b_{ij}^3\ge-b_{ij}^2/n$, which gives the bound for
$\sigma_3$ by \eqref{eq:sigma23}. If all lines have sum of squares at most $\mu$, then
$L_R\le\mu r^2$ and $L_C\le\mu r^2$, and \eqref{eq:sigma4low} gives the bound for $\sigma_4$.

(b) Write $\sum$ for sums over all entries of $X$. By Lemma~\ref{lem:identities},
$\sum x=-n$ and $\sum x^2=n+V$. Every entry is an integer $x\ge-1$, so
$x^3-x=(x-1)x(x+1)\ge0$ and $(x^3-x)(x+4/n)\ge0$. Hence $\sum x^3\ge-n$ and
\[
\sum x^4+\frac4n\sum x^3=(n+V)-4+\sum(x^3-x)\Bigl(x+\frac4n\Bigr)\ \ge\ n+V-4 .
\]
Expanding $b=(x+1/n)/d$,
\begin{align*}
d^3\sum b^3&=\sum x^3+\frac3n(n+V)-\frac3n+\frac1n\ \ge\ -n+3+\frac{3V-2}{n},\\
d^4\sum b^4&=\sum x^4+\frac4n\sum x^3+\frac{6(n+V)}{n^2}-\frac4{n^2}+\frac1{n^2}
\ \ge\ n+V-4+\frac{6(n+V)-3}{n^2}.
\end{align*}
So $\sum b^3\ge C_3$ and $\sum b^4\ge C_4$. By Lemma~\ref{lem:identities}(c), if the row costs
are $v_i$ then $L_R=\sum_i(q+v_i)^2/d^4=(nq^2+2qV+\sum_iv_i^2)/d^4\le L$, and likewise
$L_C\le L$. Now \eqref{eq:floorB} follows from \eqref{eq:sigma23} and \eqref{eq:sigma4low}.
\end{proof}

\section{Polarization and the terms of higher degree}\label{sec:polar}

Let $\cH=\{x\in\R^n:\sum_jx_j=0\}$, with the Euclidean norm. For $2\le k\le n$ let $e_k$ be
the elementary symmetric polynomial of degree $k$ in $n$ variables, and let
\[
\te_k(x^{(1)},\dots,x^{(k)})=\frac{1}{k!}\sum_{(j_1,\dots,j_k)}x^{(1)}_{j_1}\cdots x^{(k)}_{j_k}
\]
be its polarization, where the sum runs over the $k$-tuples of distinct indices. So $\te_k$
is symmetric and multilinear, and $\te_k(x,\dots,x)=e_k(x)$. Put
\[
E_{n,k}=\max\bigl\{|e_k(x)|:\ x\in\cH,\ \|x\|=1\bigr\}.
\]

\subsection*{The norm of the polarization}
On a real Hilbert space, a symmetric multilinear form and its restriction to the diagonal
have the same norm. This is a classical theorem of Banach \cite{Ban38}. We include a short
proof in the finite-dimensional case.

\begin{lemma}\label{lem:banach}
Let $\Phi$ be a symmetric $k$-linear form on a finite-dimensional real inner product space.
Then
\[
\max_{\|x_1\|=\dots=\|x_k\|=1}|\Phi(x_1,\dots,x_k)|=\max_{\|x\|=1}|\Phi(x,\dots,x)| .
\]
In particular $|\te_k(x^{(1)},\dots,x^{(k)})|\le E_{n,k}\prod_t\|x^{(t)}\|$ for all
$x^{(1)},\dots,x^{(k)}\in\cH$.
\end{lemma}

\begin{proof}
Let $M$ be the left side; we may assume $M>0$. The $k$-tuples of unit vectors with
$|\Phi|=M$ form a nonempty compact set. Among them choose $(x_1,\dots,x_k)$ for which
$\|s\|^2$ is largest, where $s=x_1+\dots+x_k$. Replacing $x_i$ by $-x_i$ gives another such
tuple, with sum $s-2x_i$, so $\|s-2x_i\|^2\le\|s\|^2$, that is, $\langle s,x_i\rangle\ge1$
for every $i$.

Consider two of the vectors, say $x=x_1$ and $y=x_2$. The bilinear form
$(x',y')\mapsto\Phi(x',y',x_3,\dots,x_k)$ is symmetric, so it equals
$\langle\Gamma x',y'\rangle$ for a self-adjoint operator $\Gamma$, and $\|\Gamma\|_{\op}\le M$
by the definition of $M$. Let $\lambda=\langle\Gamma x,y\rangle$, so $|\lambda|=M$. Then
$M=|\langle\Gamma x,y\rangle|\le\|\Gamma x\|\le M$, so equality holds in the Cauchy--Schwarz
inequality and $\Gamma x=\lambda y$. In the same way $\Gamma y=\lambda x$. Since
$\langle s,x+y\rangle\ge2$, we have $x+y\ne0$. Put $z=(x+y)/\|x+y\|$. Then
$\langle\Gamma z,z\rangle=\lambda$, so $(z,z,x_3,\dots,x_k)$ is again a tuple with
$|\Phi|=M$. Its sum is $s'=s+c\,(x+y)$ with $c=2/\|x+y\|-1\ge0$, and
\[
\|s'\|^2=\|s\|^2+2c\,\langle s,x+y\rangle+c^2\|x+y\|^2\ \ge\ \|s\|^2+4c .
\]
By the choice of the tuple, $c=0$. So $\|x+y\|=2$ and $x=y$. Hence all $x_i$ are equal, and
$M=|\Phi(x_1,\dots,x_1)|$. The reverse inequality is trivial.
\end{proof}

\subsection*{The value of the constant}

\begin{lemma}\label{lem:twovalues}
For $2\le k\le n$,
\begin{equation}\label{eq:Enk}
E_{n,k}^2=\max_{1\le i\le n/2}\
\frac{\bigl([z^k]\,(1+(n-i)z)^{i}(1-iz)^{n-i}\bigr)^2}{\bigl(n\,i\,(n-i)\bigr)^{k}},
\end{equation}
where $[z^k]$ denotes the coefficient of $z^k$.
\end{lemma}

\begin{proof}
For a unit vector $x\in\cH$ the polynomial $\prod_j(t-x_j)=t^n+c_1t^{n-1}+\dots+c_n$ has
$c_m=(-1)^me_m(x)$; in particular $c_1=0$ and $c_2=e_2(x)=-\frac12$. Conversely, every monic
polynomial of degree $n$ with only real zeros, $c_1=0$ and $c_2=-\frac12$ arises in this way.
Let $\mathcal C$ be this family of polynomials; it is compact.

Fix a sign $\epsilon$. Among the members of $\mathcal C$ that maximize $\epsilon c_k$, choose
one, $p$, for which the sum of the squares of the coefficients is largest. Suppose that $p$
has at least three distinct zeros. Let $h$ be the product of the factors $t-\xi$ over the
distinct zeros $\xi$ of $p$, and write $p=gh$; then $\deg g\le n-3$. All zeros of $h$ are real
and simple, so for small $\eta>0$ the polynomials $h\pm\eta$ also have $\deg h$ real zeros,
because $h$ changes sign between suitable fixed points. Hence $p_\pm=g(h\pm\eta)=p\pm\eta g$
are monic of degree $n$ with only real zeros, and they have the same $c_1$ and $c_2$ as $p$
because $\deg g\le n-3$. So $p_\pm\in\mathcal C$. The coefficient $c_k$ of $p$ is the average
of those of $p_+$ and $p_-$, so both maximize $\epsilon c_k$. But the sum of the squares of the
coefficients is strictly convex, so it is larger at $p_+$ or at $p_-$ than at $p$, a
contradiction.

So $p$ has at most two distinct zeros, and exactly two because $c_1=0$ and $c_2\ne0$. The
corresponding vector $x$ has $i$ coordinates equal to $\alpha$ and $n-i$ equal to $\alpha'$,
with $1\le i\le n-1$, and the conditions $\sum x_j=0$, $\sum x_j^2=1$ give
$(\alpha,\alpha')=\pm(n-i,\,-i)/\sqrt{n\,i\,(n-i)}$. Then
$\sum_ke_k(x)z^k=(1+\alpha z)^i(1+\alpha'z)^{n-i}$, which gives the value of $e_k(x)^2$ in
\eqref{eq:Enk}. Exchanging $i$ and $n-i$ replaces $x$ by $-x$, so it suffices to take
$i\le n/2$.
\end{proof}

\subsection*{The bound}
Put
\[
f(t)=1+\sum_{h\ge2}\frac{(h-1)\,t^h}{h!}=2+(t-1)e^{t}.
\]

\begin{proposition}\label{prop:tail}
Let $B\ne0$ be a real $n\times n$ matrix with all line sums zero, let $r=\|B\|_F$ and
$W=B/r$, and let $\theta_i$ be the sum of the squares of row $i$ of $W$, so that
$\sum_i\theta_i=1$. Then for $2\le k\le n$,
\begin{equation}\label{eq:tail}
a_k\,|\sigma_k(B)|\ \le\ r^{k}E_{n,k}\,
\min\Bigl\{\,n^{k/2},\ \ a_k\,k!\,[z^k]\prod_{i=1}^{n}f\bigl(\sqrt{\theta_i}\,z\bigr)\Bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
We have $\sigma_k(B)=r^k\sigma_k(W)$. Let $w_1,\dots,w_n\in\cH$ be the rows of $W$; then
$\|w_i\|^2=\theta_i$ and $\sum_iw_i=0$. By \eqref{eq:ordered},
\begin{equation}\label{eq:sigmaW}
\sigma_k(W)=\sum_{(i_1,\dots,i_k)}\te_k(w_{i_1},\dots,w_{i_k}),
\end{equation}
where the sum runs over the $k$-tuples of distinct rows.

\emph{First bound.} By Lemma~\ref{lem:banach} each term is at most
$E_{n,k}\prod_t\sqrt{\theta_{i_t}}$ in absolute value, so
$|\sigma_k(W)|\le E_{n,k}\,k!\,e_k(\sqrt{\theta_1},\dots,\sqrt{\theta_n})$. For nonnegative
$y_1,\dots,y_n$ we have $e_k(y)\le\binom nk(\sum_jy_j/n)^k$, because replacing two coordinates
by their mean does not decrease $e_k$. As $\sum_i\sqrt{\theta_i}\le\sqrt n$, this gives
$|\sigma_k(W)|\le E_{n,k}\,n(n-1)\cdots(n-k+1)\,n^{-k/2}=E_{n,k}\,n^{k/2}/a_k$.

\emph{Second bound.} In \eqref{eq:sigmaW} apply Lemma~\ref{lem:distinct}:
\[
\sigma_k(W)=\sum_{\pi\in S_k}\sgn(\pi)\sum_{i}\te_k(w_{i_1},\dots,w_{i_k}),
\]
where the inner sum is over all $i\in\{1,\dots,n\}^k$ constant on the cycles of $\pi$. If
$\pi$ has a fixed point $t$, the inner sum vanishes, because $i_t$ is free, $\te_k$ is linear
in its $t$-th argument and $\sum_iw_i=0$. For the other $\pi$, collect the terms according to
$i$. A given $i$ occurs for the permutations without fixed points whose cycles lie in the
classes of equal labels of $i$. If these classes have sizes $h_1,\dots,h_b$, the sum of the
signs of these permutations is $\omega_{h_1}\cdots\omega_{h_b}$, where $\omega_h$ is the sum
of the signs of the permutations of $h$ points without fixed points. The exponential
generating function of the $\omega_h$ is
$\exp\bigl(\sum_{j\ge2}(-1)^{j-1}z^j/j\bigr)=(1+z)e^{-z}$, so
$\omega_h=(-1)^{h-1}(h-1)$ for $h\ge1$. Hence, by Lemma~\ref{lem:banach},
\[
|\sigma_k(W)|\ \le\ E_{n,k}\sum_{i\in\{1,\dots,n\}^k}\ \prod_{\text{classes}}(h-1)\ \prod_{t=1}^{k}\sqrt{\theta_{i_t}},
\]
where the first product is over the classes of equal labels of $i$ and $h$ is the size of
the class. A labelling $i$ assigns to each row the set of positions that carry its label. A
row with $h$ positions contributes $(h-1)\theta^{h/2}$ if $h\ge1$ and $1$ if $h=0$. So the sum
equals $k!\,[z^k]\prod_{i}f(\sqrt{\theta_i}z)$.
\end{proof}

\begin{corollary}\label{cor:tail}
In the situation of Proposition~\ref{prop:tail}, suppose that $r\le R$ and that every row of
$B$ has sum of squares at most $\mu$. Then for $2\le k\le n$,
\begin{equation}\label{eq:tailS}
\frac{a_k\,|\sigma_k(B)|}{r^2}\ \le\ E_{n,k}\,
\min\Bigl\{\,n^{k/2}R^{k-2},\ \ a_k\sum_{b=1}^{\lfloor k/2\rfloor}\frac{S_{k,b}}{a_b}\,
\mu^{(k-2b)/2}R^{2b-2}\Bigr\},
\end{equation}
where the numbers $S_{k,b}$ are defined by $S_{0,0}=1$, $S_{k,0}=0$ for $k\ge1$, and
\[
S_{k,b}=\sum_{h=2}^{k}\binom{k-1}{h-1}(h-1)\,S_{k-h,\,b-1}\qquad(b\ge1).
\]
\end{corollary}

\begin{proof}
The first bound follows from \eqref{eq:tail}. For the second, $S_{k,b}$ is the sum of
$\prod(h-1)$ over the partitions of $\{1,\dots,k\}$ into $b$ classes of sizes $h\ge2$; the
recursion chooses the class of the element $1$. For a partition with class sizes
$h_1,\dots,h_b$, the labellings $i$ with these classes contribute
$\prod(h_l-1)\sum\prod_l\theta_{i_l}^{h_l/2}$ to the sum in the proof of
Proposition~\ref{prop:tail}, where the inner sum is over $b$-tuples of distinct rows. Since
$\theta_i\le\mu/r^2$ and $\sum_l(h_l-2)=k-2b$,
\[
\sum_{(i_1,\dots,i_b)}\prod_{l}\theta_{i_l}^{h_l/2}\ \le\ \Bigl(\frac{\mu}{r^2}\Bigr)^{(k-2b)/2}
b!\,e_b(\theta_1,\dots,\theta_n)\ \le\ \Bigl(\frac{\mu}{r^2}\Bigr)^{(k-2b)/2}\frac{1}{a_b},
\]
by the inequality for $e_b$ used above and $\sum_i\theta_i=1$. Multiply by $a_kr^{k-2}E_{n,k}$
and use $r^{2b-2}\le R^{2b-2}$.
\end{proof}

We also need bounds that are uniform in $n$ and $k$.

\begin{lemma}\label{lem:envelope}
For $2\le k\le n$,
\begin{equation}\label{eq:envelope}
E_{n,k}\le\Bigl(\frac ek\Bigr)^{k/2},\qquad
\frac{a_k\,|\sigma_k(B)|}{r^{k}}\le3\sqrt k\ b_*^{\,k},\qquad
b_*=\begin{cases}5/3&\text{if }2k\le n,\\ 12/5&\text{if }2k>n,\end{cases}
\end{equation}
for every $B$ as in Proposition~\ref{prop:tail}.
\end{lemma}

\begin{proof}
Let $y\in\cH$ be a unit vector and $|z|=t$. By the arithmetic--geometric mean inequality,
\[
\prod_j|1+zy_j|^2\le\Bigl(\frac1n\sum_j\bigl(1+2y_j\operatorname{Re}z+t^2y_j^2\bigr)\Bigr)^{n}
=\Bigl(1+\frac{t^2}{n}\Bigr)^{n}.
\]
Since $e_k(y)$ is the coefficient of $z^k$ in $\prod_j(1+zy_j)$, Cauchy's formula gives
$|e_k(y)|\le t^{-k}(1+t^2/n)^{n/2}$. With $t^2=nk/(n-k)$, and $t\to\infty$ if $k=n$, this is
\[
E_{n,k}\le k^{-k/2}e^{\Delta/2},\qquad \Delta=(n-k)\log\frac{n}{n-k}\ \le k\quad(\Delta=0\text{ if }k=n).
\]
This proves the first claim.

Next, $f(t)\le e^{t^2}$ for $t\ge0$: both sides are $1$ at $t=0$, and
$f'(t)=te^{t}\le2te^{t^2}$ because $e^{t-t^2}\le e^{1/4}<2$. The coefficients of $f$ are
nonnegative, so for every $t>0$
\[
[z^k]\prod_if(\sqrt{\theta_i}z)\le t^{-k}\prod_if(\sqrt{\theta_i}t)\le t^{-k}e^{t^2},
\]
and $t^2=k/2$ gives the bound $(2e/k)^{k/2}$. Further,
$\log a_k=\sum_{j=0}^{k-1}-\log(1-j/n)\le\int_0^k-\log(1-x/n)\,dx=k-\Delta$, and
$\log k!\le\int_1^k\log x\,dx+\frac12\log k$ by concavity of the logarithm, so
$k!\le e\sqrt k\,(k/e)^k$. By \eqref{eq:tail},
\[
\frac{a_k|\sigma_k(B)|}{r^k}\le k^{-k/2}e^{\Delta/2}\cdot e^{k-\Delta}\cdot e\sqrt k\,\Bigl(\frac ke\Bigr)^{k}\cdot\Bigl(\frac{2e}{k}\Bigr)^{k/2}
=e\sqrt k\ 2^{k/2}e^{(k-\Delta)/2}.
\]
If $2k\le n$, then $\Delta\ge k\log2$, because $x\log(1+k/x)$ increases with $x$; the bound
is then $e\sqrt k\,e^{k/2}$. Otherwise we use $\Delta\ge0$ and get $e\sqrt k\,(2e)^{k/2}$.
Finally $e<11/4$, so $e<3$, $\sqrt e<5/3$ and $\sqrt{2e}<12/5$.
\end{proof}

\section{Orders \texorpdfstring{$n\ge200$}{n >= 200}: a three-step contraction}\label{sec:large}

In this section $n\ge200$, so $d\ge199$.

\begin{lemma}\label{lem:tau}
Let $t_d=\dfrac{1}{2d}+\dfrac{1}{20d^2}$. Then
\begin{equation}\label{eq:tau}
\log\tau\le t_d\qquad\text{and}\qquad \tau-1\le\frac{1}{2d}+\frac{1}{2d^2}.
\end{equation}
\end{lemma}

\begin{proof}
We have $\tau=(D_n/n!)\,(n/d)^n$. Since $D_n/n!=\sum_{j=0}^n(-1)^j/j!$ is a partial sum of the
alternating series for $e^{-1}$, $D_n/n!\le e^{-1}(1+e/(n+1)!)$, and $e<3$. Also
$n\log(n/d)=d\,(1+x)\log(1+x)$ with $x=1/d$, and $(1+x)\log(1+x)\le x+x^2/2$. Therefore
$\log\tau\le-1+3/(n+1)!+1+1/(2d)$, and $(n+1)!\ge60d^2$. This is the first claim. Then
$\tau-1\le e^{t_d}-1\le t_d/(1-t_d)$, and $t_d/(1-t_d)\le1/(2d)+1/(2d^2)$ is equivalent to
$8d^2-11d-1\ge0$.
\end{proof}

\begin{lemma}[A priori bounds]\label{lem:apriori}
Let $U$ be a competitor. Then every line of $U$ has cost at most $d+\frac1{10}$, every line
of $B$ has sum of squares at most
\begin{equation}\label{eq:mu0}
\frac1d+\frac{11}{10d^2},
\end{equation}
and
\begin{equation}\label{eq:r0}
r^2\ \le\ \frac1d+\frac{n}{20d}+\frac{n}{200d^2}+\frac{171\,n}{20\,(n-19)(n-20)}\ <\ \frac19 .
\end{equation}
\end{lemma}

\begin{proof}
For $x>1$ we have $\log G(x)=(x-1)\log(1-1/x)$ and
\[
-(\log G)'(x)=-\log\Bigl(1-\frac1x\Bigr)-\frac1x=\sum_{j\ge2}\frac{1}{j\,x^j}\in\Bigl[0,\ \frac{1}{2x(x-1)}\Bigr].
\]
So $G$ is decreasing, and for $2\le i\le19$,
\[
\log G(n-i)-\log G(d)\le\frac{i-1}{2(n-i)(n-i-1)}\le\frac{i-1}{2(n-19)(n-20)} .
\]
In \eqref{eq:logRk} the term $j=n$ is nonpositive and the term $j=d$ is zero. Hence, by
Lemma~\ref{lem:tau},
\[
\log R_1\le t_d,\qquad \log R_{20}\le t_d+\frac{171}{2(n-19)(n-20)},
\]
since $1+2+\dots+18=171$. Now use \eqref{eq:budget} and $\beta\ge1/(2d^2)$. With $k=1$, a
line of cost $v$ satisfies $v\le2d^2t_d=d+\frac1{10}$, and by Lemma~\ref{lem:identities}(c)
its sum of squares in $B$ is at most $(1+d+\frac1{10})/d^2$. With $k=20$, the $20$ rows of
largest cost carry at least $20V/n$, so $V\le\frac{n}{20}\cdot2d^2\log R_{20}$, and
$r^2=1/d+V/d^2$ gives the first inequality in \eqref{eq:r0}. Its right side decreases with
$n$, and for $n=200$ it equals $1545199/14335562<1/9$.
\end{proof}

For $R>0$ and $c\ge2$ with $bR\,(1+1/(2c))<1$ put
\[
F(b,c,R)=\frac{3\sqrt c\ b^{c}R^{c-2}}{1-bR\,(1+1/(2c))} ,
\]
and for $R,m>0$ with $\frac{12}{5}R\,(1+\frac1{200})<1$ let
\[
\cL(n,R,m)=\frac{2a_3}{3n}+\frac54\,a_4m^2
+\sum_{k=5}^{12}a_k\Bigl(\frac{11}{4k}\Bigr)^{k/2}\sum_{b=1}^{\lfloor k/2\rfloor}S_{k,b}\,m^{k-2b}R^{2b-2}
+F\bigl(\tfrac53,13,R\bigr)+F\bigl(\tfrac{12}5,100,R\bigr).
\]

\begin{lemma}[Loss]\label{lem:loss}
Suppose that $r\le R$ and that every line of $B$ has sum of squares at most $m^2$. Then
\[
\frac{\per A}{\delta_n}-1\ \ge\ r^2\Bigl(\frac{a_2}{2}-\cL(n,R,m)\Bigr).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:expansion} and \eqref{eq:sigma23}, $\per A/\delta_n-1=a_2r^2/2+\sum_{k\ge3}H_k$.
By \eqref{eq:floorA} with $\mu=m^2$, $H_3\ge-2a_3r^2/(3n)$ and $H_4\ge-\frac54a_4m^2r^2$. For
$5\le k\le12$ we use the second bound of \eqref{eq:tailS}, with $1/a_b\le1$ and
$E_{n,k}\le(e/k)^{k/2}\le(11/(4k))^{k/2}$. For $k\ge13$ we use \eqref{eq:envelope}:
$|H_k|/r^2\le3\sqrt k\,b_*^kR^{k-2}$. The indices with $2k>n$ satisfy $k>100$. So the sum over
$k\ge13$ is at most
$\sum_{k\ge13}3\sqrt k\,(5/3)^kR^{k-2}+\sum_{k\ge100}3\sqrt k\,(12/5)^kR^{k-2}$. In a sum
$\sum_{k\ge c}3\sqrt k\,b^kR^{k-2}$ the ratio of consecutive terms is at most
$bR\,(1+1/(2c))$, so the sum is at most $F(b,c,R)$.
\end{proof}

\begin{lemma}\label{lem:table}
For every $n\ge200$,
\begin{align*}
\cL\bigl(n,\tfrac13,\tfrac1{14}\bigr)&<\tfrac14,\\
d\,\cL\Bigl(n,\tfrac17\sqrt{\tfrac{199}{d}},\tfrac1{14}\sqrt{\tfrac{199}{d}}\Bigr)&<4,\\
d\,\cL\Bigl(n,\tfrac3{40}\sqrt{\tfrac{199}{d}},\tfrac1{66}\sqrt{\tfrac{199}{d}}\Bigr)&<\tfrac9{10}.
\end{align*}
\end{lemma}

\begin{proof}
For $n=200$ the five terms of $\cL$, multiplied by the indicated factor and rounded up, are
given in Table~\ref{tab:stages}.
\begin{table}[ht]
\centering
\begin{tabular}{ccccccccc}
\toprule
$R$ & $m$ & factor & cubic & quartic & degrees $5$--$12$ & $F(\frac53,13,R)$ & $F(\frac{12}5,100,R)$ & total\\
\midrule
$1/3$ & $1/14$ & $1$ & $0.00339$ & $0.00658$ & $0.07758$ & $0.11051$ & $0.00001$ & $0.19807$\\
$1/7$ & $1/14$ & $199$ & $0.67341$ & $1.30802$ & $1.84437$ & $0.00111$ & $0.00001$ & $3.82692$\\
$3/40$ & $1/66$ & $199$ & $0.67341$ & $0.05886$ & $0.09378$ & $0.00001$ & $0.00001$ & $0.82607$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for the terms of $\cL(200,R,m)$, times the factor.}\label{tab:stages}
\end{table}
These are finite sums of explicit numbers. For a reproducible evaluation, every square root
$\sqrt x$ is replaced by the upper bound $(1+\lfloor\sqrt{10^{28}x}\rfloor)/10^{14}$, with
$x=(11/(4k))^k$ for the powers, the rest is computed with exact rationals, and each term is
rounded up to five decimals.

It remains to pass from $200$ to $n\ge200$. The numbers $a_k$ decrease with $n$. In the first
line $R$ and $m$ do not depend on $n$, so every term is at most its value at $n=200$. In the
other two lines write $R=R_0\sqrt{199/d}$ and $m=m_0\sqrt{199/d}$. Then
$d\cdot2a_3/(3n)=\frac23\,n/(n-2)$ decreases with $n$, and $d\,m^2=199\,m_0^2$. Each term of
degree $k\ge5$ contains $m^{k-2b}R^{2b-2}$, of total degree $k-2\ge2$ in $(R,m)$, so after
multiplication by $d$ it is at most $199$ times its value at $n=200$. The same holds for the
two functions $F$, whose numerators contain $R^{c-2}$ with $c\ge13$ and whose denominators
increase when $R$ decreases.
\end{proof}

\begin{proposition}\label{prop:large}
Let $n\ge200$. Then there is no competitor.
\end{proposition}

\begin{proof}
Let $U$ be a competitor. Then $\per A/\delta_n\le\tau$, so Lemma~\ref{lem:loss} gives
\begin{equation}\label{eq:squeeze}
r^2\Bigl(\frac{a_2}{2}-\cL(n,R,m)\Bigr)\ \le\ \tau-1\ \le\ \frac{1}{2d}+\frac{1}{2d^2}
\end{equation}
whenever $r\le R$ and every line of $B$ has sum of squares at most $m^2$. Recall that
$a_2=1+1/d$ and $r^2=(1+V/d)/d$.

\emph{Step 1.} By Lemma~\ref{lem:apriori}, $r\le\frac13$, and every line of $B$ has sum of
squares at most $(1+\frac{11}{1990})/d<\frac{199}{196\,d}\le\frac1{196}$. By
Lemma~\ref{lem:table}, $\cL<\frac14$, and \eqref{eq:squeeze} gives
$r^2\le4(\tau-1)\le4/d$.

\emph{Step 2.} Since $4<199/49$, we now have $r\le\frac17\sqrt{199/d}$, and the lines of $B$
have sums of squares at most $\frac{199}{196\,d}$, as in Step~1. By Lemma~\ref{lem:table},
$\cL<4/d$, and \eqref{eq:squeeze} becomes
\[
\Bigl(\frac12-\frac{7}{2d}\Bigr)\Bigl(1+\frac Vd\Bigr)\le\frac12+\frac1{2d},
\qquad\text{that is,}\qquad V\le\frac{8d}{d-7}\le\frac{199}{24}.
\]
As $V$ is even, $V\le8$.

\emph{Step 3.} Now $d\,r^2\le1+\frac8{199}<199\,(\frac3{40})^2$, so $r\le\frac3{40}\sqrt{199/d}$.
Every line has cost at most $8$, so its sum of squares in $B$ is at most $(q+8)/d^2<9/d^2$,
and $9/199<199/66^2$. By Lemma~\ref{lem:table}, $\cL<9/(10d)$, and \eqref{eq:squeeze} becomes
\[
\Bigl(\frac12-\frac{2}{5d}\Bigr)\Bigl(1+\frac Vd\Bigr)\le\frac12+\frac1{2d},
\qquad\text{that is,}\qquad V\le\frac{9/10}{1/2-2/(5d)}\le\frac{1791}{991}<2 .
\]
This contradicts $V\ge2$.
\end{proof}

\section{A second bound for the terms of high degree}\label{sec:split}

The bound of this section is used only for eight cells of the computation in
Section~\ref{sec:finite}. Let $B\ne0$ be a real $n\times n$ matrix with all line sums zero,
$r=\|B\|_F$ and $W=B/r$. Let $0<h\le1$ be a number with $\|W\|_{\op}^2\le h$. Put
$N=\lfloor1/h\rfloor$, $\rho=1-Nh$, and
\[
H^*_j=[z^j]\,(1-hz)^{-N}(1-\rho z)^{-1}\qquad(j\ge0).
\]
For integers $0\le t\le a\le n$ put
\[
g_{a,t}=\sum_{\ell=t}^{a}(a-\ell)!\,\Bigl(-\frac1n\Bigr)^{a-\ell}\binom{a-t}{\ell-t}\binom{n-\ell-t}{a-\ell},
\]
and for $1\le i\le j$ with $i+j=k\le n$ put
\[
L_{ij}=\frac{a_k}{\binom ki}\ \max_{0\le t\le i}\ g_{i,t}\,g_{j,t}\binom{n-i-t}{j-t}\binom{n-j-t}{i-t}.
\]

\begin{proposition}\label{prop:split}
With these notations, $a_k\,|\sigma_k(B)|\le r^{k}L_{ij}\sqrt{H^*_i\,H^*_j}$.
\end{proposition}

The proof uses the decomposition of the functions on the $a$-subsets of
$\{1,\dots,n\}$ into harmonic components. We recall it with proofs. For $0\le a\le n$ let
$\cV_a$ be the space of real functions on the $a$-subsets, with the standard inner product.
Define $U_+\colon\cV_a\to\cV_{a+1}$ and its transpose $D_-\colon\cV_{a+1}\to\cV_a$ by
\[
(U_+\psi)(S')=\sum_{S\subset S',\ |S|=a}\psi(S),\qquad (D_-\psi)(S)=\sum_{S'\supset S,\ |S'|=a+1}\psi(S').
\]
For $0\le t\le n/2$ let $\cK_t$ be the kernel of $D_-$ on $\cV_t$ (and $\cK_0=\cV_0$). For
$\psi\in\cK_t$ and $a\ge t$ define $\psi_a\in\cV_a$ by
$\psi_a(S)=\sum_{Z\subseteq S,\ |Z|=t}\psi(Z)$.

\begin{lemma}\label{lem:johnson}
\begin{itemize}
\item[(a)] On $\cV_a$, $D_-U_+-U_+D_-=(n-2a)I$. For $t\le n/2$ the dimension of $\cK_t$ is
$\binom nt-\binom n{t-1}$.
\item[(b)] For $\psi\in\cK_t$ and $t\le a<n-t$: $U_+\psi_a=(a+1-t)\,\psi_{a+1}$ and
$D_-\psi_{a+1}=(n-a-t)\,\psi_a$. Also $D_-\psi_t=0$.
\item[(c)] For $t\le a\le n-t$ the map $\psi\mapsto\psi_a$ is injective on $\cK_t$. Let
$\cV_{a,t}$ be its image. Then $\cV_a$ is the orthogonal direct sum of the spaces $\cV_{a,t}$
with $0\le t\le\min(a,n-a)$.
\item[(d)] Let $\psi\in\cK_t$, let $t\le j\le n-t$, and let $S$ be an $i$-subset. Then
\[
\sum_{|S'|=j,\ S'\cap S=\emptyset}\psi_j(S')=(-1)^t\binom{n-i-t}{j-t}\,\psi_i(S),
\]
where $\psi_i=0$ if $i<t$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Both $D_-U_+\psi(S)$ and $U_+D_-\psi(S)$ contain the sum of $\psi(S\setminus\{y\}\cup\{x\})$
over $y\in S$, $x\notin S$; in addition the first contains $(n-a)\psi(S)$ and the second
$a\,\psi(S)$. Hence $\|U_+\psi\|^2=\|D_-\psi\|^2+(n-2a)\|\psi\|^2$, so $U_+$ is injective on
$\cV_a$ for $a<n/2$, and $D_-\colon\cV_t\to\cV_{t-1}$ is surjective for $t\le n/2$.

(b) A $t$-subset $Z$ of an $(a+1)$-set $S'$ lies in $a+1-t$ of the $a$-subsets of $S'$; this
gives the first formula. For the second,
\[
(D_-\psi_{a+1})(S)=\sum_{x\notin S}\psi_{a+1}(S\cup\{x\})=(n-a)\,\psi_a(S)+\sum_{Z'\subseteq S,\ |Z'|=t-1}\ \sum_{x\notin S}\psi(Z'\cup\{x\}).
\]
Since $D_-\psi=0$, the inner sum equals $-\sum_{x\in S\setminus Z'}\psi(Z'\cup\{x\})$, and
every $t$-subset $Z$ of $S$ arises from $t$ pairs $(Z',x)$. So the double sum is
$-t\,\psi_a(S)$.

(c) By (b), $\|\psi_{a+1}\|^2=\langle U_+\psi_a,\psi_{a+1}\rangle/(a+1-t)
=\frac{n-a-t}{a+1-t}\|\psi_a\|^2$, so $\psi_a\ne0$ for $\psi\ne0$ and $t\le a\le n-t$. Let
$\psi\in\cK_t$ and $\psi'\in\cK_{t'}$ with $t<t'\le a$. By (b), $\psi'_a$ is a multiple of
$U_+^{a-t'}\psi'$, and $D_-^{a-t'}\psi_a$ is a multiple of $\psi_{t'}$, which is a multiple of
$U_+\psi_{t'-1}$. So $\langle\psi_a,\psi'_a\rangle$ is a multiple of
$\langle\psi_{t'-1},D_-\psi'\rangle=0$. Finally the dimensions add up:
$\sum_{t=0}^{\min(a,n-a)}\bigl(\binom nt-\binom n{t-1}\bigr)=\binom na$.

(d) A $t$-set $Z$ disjoint from $S$ lies in $\binom{n-i-t}{j-t}$ of the $j$-sets disjoint from
$S$. So the left side is $\binom{n-i-t}{j-t}\sum_{Z\cap S=\emptyset}\psi(Z)$. By
inclusion--exclusion,
$\sum_{Z\cap S=\emptyset}\psi(Z)=\sum_{Y\subseteq S}(-1)^{|Y|}\sum_{Z\supseteq Y}\psi(Z)$.
For $|Y|<t$ the inner sum is a multiple of $(D_-^{\,t-|Y|}\psi)(Y)=0$, and for $|Y|=t$ it is
$\psi(Y)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:split}]
We work in the tensor powers of $\R^n$ with their standard inner products. Let
$e_1,\dots,e_n$ be the standard basis.

\emph{Step 1: a quadratic form.} Let
\[
w=\sqrt{\frac{a_k}{k!}}\ \sum_{(u_1,\dots,u_k)}Qe_{u_1}\otimes\dots\otimes Qe_{u_k},
\]
where the sum is over the $k$-tuples of distinct indices. Then $w$ is a symmetric tensor.
Since $QWQ=W$, \eqref{eq:ordered} gives
$\langle w,W^{\otimes k}w\rangle=a_k\sigma_k(W)=a_k\sigma_k(B)/r^k$.

\emph{Step 2: splitting.} Identify $(\R^n)^{\otimes k}$ with
$(\R^n)^{\otimes i}\otimes(\R^n)^{\otimes j}$ and regard $w$ as a linear map
$\cM\colon(\R^n)^{\otimes j}\to(\R^n)^{\otimes i}$. Then
$\langle w,W^{\otimes k}w\rangle=\langle\cM,\,W^{\otimes i}\cM\,(W^{\otimes j})\T\rangle$, the
inner product of matrices. Let $W_a$ be the restriction of $W^{\otimes a}$ to the symmetric
tensors of degree $a$, extended by zero on the orthogonal complement. As $w$ is symmetric,
$\cM$ maps into the symmetric tensors and vanishes on the complement of the symmetric
tensors, so we may replace $W^{\otimes i}$ and $W^{\otimes j}$ by $W_i$ and $W_j$. By the
Cauchy--Schwarz inequality,
\[
|\langle\cM,W_i\cM W_j\T\rangle|=|\langle W_i\T\cM,\cM W_j\T\rangle|
\le\|\cM\|_{\op}^2\,\|W_i\|_F\,\|W_j\|_F .
\]

\emph{Step 3: the factors $\|W_a\|_F$.} Let $\lambda_1,\dots,\lambda_n$ be the eigenvalues
of $W\T W$. Then $\|W_a\|_F^2$ is the trace of the $a$-th symmetric power of $W\T W$, which is
$[z^a]\prod_l(1-\lambda_lz)^{-1}$. We have $\sum_l\lambda_l=1$ and $0\le\lambda_l\le h$. For
every $m\ge1$ the convex function $\sum_l\lambda_l^m$ attains its maximum over this polytope
at a vertex, and the vertices have $N$ coordinates equal to $h$, one equal to $\rho$ and the
others zero. So $\sum_l\lambda_l^m\le Nh^m+\rho^m$. The series
$\log\prod_l(1-\lambda_lz)^{-1}=\sum_{m\ge1}(\sum_l\lambda_l^m)\,z^m/m$ is therefore
dominated coefficientwise by the logarithm of $(1-hz)^{-N}(1-\rho z)^{-1}$, and so are the
exponentials. Hence $\|W_a\|_F^2\le H^*_a$.

\emph{Step 4: the norm of $\cM$.} For an $a$-subset $S$ let $y_S$ be $(a!)^{-1/2}$ times the
sum of $Qe_{u_1}\otimes\dots\otimes Qe_{u_a}$ over the orderings $(u_1,\dots,u_a)$ of $S$, and
let $Y_a$ be the linear map from $\cV_a$ to the tensors of degree $a$ that sends the
indicator of $S$ to $y_S$. Splitting a $k$-tuple of distinct indices into its first $i$ and
its last $j$ entries gives
\[
\cM=\sqrt{\frac{a_k}{\binom ki}}\ Y_i\,D\,Y_j\T,
\]
where $D\colon\cV_j\to\cV_i$ is the disjointness matrix: $D_{S,S'}=1$ if
$S\cap S'=\emptyset$ and $0$ otherwise. The Gram matrix $\Gamma_a=Y_a\T Y_a$ has the entries
\[
\langle y_S,y_{S'}\rangle=\per Q[S,S']=\sum_{\ell}\binom{|S\cap S'|}{\ell}(a-\ell)!\Bigl(-\frac1n\Bigr)^{a-\ell},
\]
where $Q[S,S']$ is the submatrix with rows $S$ and columns $S'$; the last expression is
obtained by choosing $\ell$ diagonal entries of $Q=I-J/n$. The matrix with entries
$\binom{|S\cap S'|}{\ell}$ equals $U_+^{a-\ell}D_-^{a-\ell}/((a-\ell)!)^2$. By
Lemma~\ref{lem:johnson}(b) it acts on $\cV_{a,t}$ as multiplication by
$\binom{a-t}{\ell-t}\binom{n-\ell-t}{a-\ell}$ if $\ell\ge t$ and by $0$ if $\ell<t$. So
$\Gamma_a$ acts on $\cV_{a,t}$ as multiplication by $g_{a,t}$. By
Lemma~\ref{lem:johnson}(d), $D$ maps $\psi_j$ to $(-1)^t\binom{n-i-t}{j-t}\psi_i$ and $D\T$
maps $\psi_i$ to $(-1)^t\binom{n-j-t}{i-t}\psi_j$.

The nonzero eigenvalues of $\cM\cM\T=\frac{a_k}{\binom ki}Y_iD\Gamma_jD\T Y_i\T$ are those of
$\frac{a_k}{\binom ki}D\Gamma_jD\T\Gamma_i$. By the above and Lemma~\ref{lem:johnson}(c), this
operator acts on each $\cV_{i,t}$, $0\le t\le i$, as multiplication by
$\frac{a_k}{\binom ki}g_{i,t}g_{j,t}\binom{n-i-t}{j-t}\binom{n-j-t}{i-t}$. Hence
$\|\cM\|_{\op}^2=L_{ij}$, and the proposition follows from Steps 1 to 3.
\end{proof}

To apply Proposition~\ref{prop:split} we need a bound for $\|W\|_{\op}$. The next lemma gives
one from the costs alone.

\begin{lemma}[Spectral bound]\label{lem:opcap}
Let $B$ be the matrix of Section~\ref{sec:notation}. Let $\cP$ be a set of nonincreasing
$n$-tuples that contains the list of the row costs of $U$ and the list of its column costs,
each in nonincreasing order, and let $M_0$ be the largest first entry of an element of
$\cP$. Assume $M_0\le6$, and put
\begin{equation}\label{eq:opcap}
O=\max_{p\in\cP,\ 0\le b\le\lfloor M_0/6\rfloor}\ \Bigl(\ \sum_{l=1}^{M_0+1-3b}(1+p_l)+b\,(M_0+1)\Bigr).
\end{equation}
Then $\|W\|_{\op}^2\le O/(d+V)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:identities}, $B=QXQ/d$ and $r^2=(d+V)/d^2$, so
$\|W\|_{\op}^2\le\|X\|_{\op}^2/(d+V)$. Let $|X|$ be the matrix of absolute values. Then
$\|X\|_{\op}^2$ is at most the largest row sum of $|X|\,|X|\T$. A line of $X$ of cost $v$ has
sum of squares $1+v$, so the sum of its absolute values is at most $1+v$, because the
entries are integers. Since $v\le6$, the absolute values in the line are $0$ or $1$, except
possibly for one entry $2$; this happens only if $v=6$. Fix a row, of cost $v\le M_0$, and
let $b\in\{0,1\}$ be the number of its entries of absolute value $2$. It has $1+v-3b$ nonzero
entries. The corresponding row sum of $|X|\,|X|\T$ is the sum, over the columns $j$, of
$|x_{ij}|$ times the sum of the absolute values in column $j$. This is at most the sum of
$1+c_j$ over the $1+v-3b$ columns that meet the row in a nonzero entry, plus $b\,(1+M_0)$,
where $c_j$ is the cost of column $j$. This is at most the expression in \eqref{eq:opcap},
taken for the list $p$ of the column costs.
\end{proof}

\section{Orders 12 to 199}\label{sec:finite}

In this section $12\le n\le199$. We describe a finite computation in exact arithmetic which
shows that there is no competitor. The computation does not enumerate matrices. It works
with \emph{cells}, which are sets of possible values of the costs.

\subsection*{Caps}
The numbers $\tau$ and $R_k$ are rational. For $1\le k\le\min(20,n-1)$ let $z_k$ be the
largest even integer $s\ge0$ such that
\begin{equation}\label{eq:caprule}
1+\beta s+\frac{(\beta s)^2}{2}+\frac{(\beta s)^3}{6}\ \le\ R_k .
\end{equation}
For every $n$ in the range the computation confirms that $\tau>1$ and $R_k\ge1$. Let $U$ be
a competitor. By \eqref{eq:budget} and the exponential series, the $k$ largest row costs sum
to at most $z_k$, and so do the $k$ largest column costs. By Corollary~\ref{cor:caps},
\[
2\le V\le V_{\max}=\min_k\Bigl(z_k+2(n-k)\Bigl\lfloor\frac{z_k}{2k}\Bigr\rfloor\Bigr).
\]

\subsection*{The comparison}
By \eqref{eq:expansion} and \eqref{eq:sigma23},
\begin{equation}\label{eq:compare}
\frac{1}{r^2}\Bigl(\frac{\per A}{\delta_n}-\tau\Bigr)\ \ge\
\underbrace{\frac{a_2}{2}+\frac{1-\tau+H_3+H_4}{r^2}}_{\text{surplus}}\ -\
\underbrace{\sum_{k=5}^{n}\frac{|H_k|}{r^2}}_{\text{tail}} .
\end{equation}
For each cell we compute a lower bound for the surplus and an upper bound for the tail that
hold for every competitor in the cell. If the first exceeds the second, the cell contains no
competitor.

\subsection*{Orders 12 to 19}
Here $\min(20,n-1)=n-1$. A \emph{profile} is a nonincreasing $n$-tuple $p$ of even
nonnegative integers, with positive sum, such that $p_1+\dots+p_k\le z_k$ for
$1\le k\le n-1$. The list of the row costs of a competitor, in nonincreasing order, is a
profile, and so is the list of its column costs. All profiles are enumerated and grouped by
their sum $V$. A cell is the set $\cP$ of the profiles with a given sum. The row profile and
the column profile of a competitor with total cost $V$ both lie in $\cP$, but they need not
be equal.

For a cell, $r^2=(d+V)/d^2$ is known. The surplus is bounded below by \eqref{eq:floorB},
with $s_2=\max_{p\in\cP}\sum_lp_l^2$. For the tail we use \eqref{eq:tail}, where the numbers
$\theta_l$ are $(q+p_l)/(d+V)$ for the row profile $p$; the coefficient
$k!\,[z^k]\prod_lf(\sqrt{\theta_l}z)$ is replaced by its maximum over $p\in\cP$, separately
for each $k$.

With these bounds the comparison succeeds for all cells except the eight cells
\begin{equation}\label{eq:eight}
(n,V)=(12,22),\ (12,24),\ (12,26),\ (13,28),\ (13,30),\ (17,64),\ (17,66),\ (17,68).
\end{equation}
For these cells the bound for $|H_k|$ is replaced by the smaller of \eqref{eq:tail} and the
bound of Proposition~\ref{prop:split} with $i=\lfloor k/2\rfloor$ and $j=k-i$. In these
cells every profile has $p_1\le6$, and the number $O$ of Lemma~\ref{lem:opcap} is $17$ for
$n=12$ and $25$ for $n=13$ and $n=17$. So Lemma~\ref{lem:opcap} allows $h=\frac34$ for
$n=12,13$ and $h=\frac13$ for $n=17$.

\subsection*{Orders 20 to 199}
Here a cell is an interval $V_-\le V\le V_+$ of even integers. Put
\begin{gather*}
x=\frac{d+V_-}{d^2},\qquad R^2=\frac{d+V_+}{d^2},\\
M=\min\Bigl(V_+,\ \min_k\,2\Bigl\lfloor\frac{d\,z_k-(k-1)V_-}{2(n-k)}\Bigr\rfloor\Bigr),\qquad
\mu=\frac{q+M}{d^2}.
\end{gather*}
Then $x\le r^2\le R^2$ for every competitor in the cell. Moreover every line has cost at
most $M$. Indeed, let $v$ be the largest row cost. The other $d$ rows have total cost
$V-v\ge V_--v$, so the $k-1$ largest of them carry at least $(k-1)(V_--v)/d$. Hence
$v+(k-1)(V_--v)/d\le z_k$, that is, $v\le(d\,z_k-(k-1)V_-)/(n-k)$, and $v$ is even. So every
line of $B$ has sum of squares at most $\mu$. By \eqref{eq:floorA} and $\tau>1$, the surplus
is at least
\[
\frac{a_2}{2}-\frac{\tau-1}{x}-\frac{2a_3}{3n}+a_4\Bigl(\frac x8-\frac{5\mu}{4}\Bigr),
\]
and the tail is bounded by \eqref{eq:tailS} for each $k$ from $5$ to $n$. The computation
starts with the cell $[2,V_{\max}]$. A cell $[V_-,V_+]$ for which the comparison does not
succeed is replaced by the two cells $[V_-,V']$ and $[V'+2,V_+]$ with
$V'=2\lfloor(V_-+V_+)/4\rfloor$. The comparison never failed on a cell with $V_-=V_+$.

\subsection*{Arithmetic}
All quantities are rational numbers and are computed exactly, with the following
exceptions. A \emph{tick} is $10^{-12}$. A square root $\sqrt y$ of a rational number is
replaced by the upper bound $(1+\lfloor\sqrt{10^{24}y}\rfloor)/10^{12}$, computed with the
integer square root.
\begin{itemize}
\item In \eqref{eq:tail} each $\sqrt{\theta_l}$ is rounded up in this way. The coefficients
$c_k=k!\,[z^k]\prod_lf(\sqrt{\theta_l}z)$ are computed by starting from $c_0=1$, $c_k=0$ for
$k>0$, and replacing, for each row with rounded value $t$, $c_k$ by
$c_k+\sum_{h=2}^{k}\binom kh(h-1)\,t^h\,c_{k-h}$.
\item For each degree $k$ the square of the upper bound for $|H_k|/r^2$ is computed exactly
and its root is rounded up. The numbers $E_{n,k}^2$ are computed from \eqref{eq:Enk}: the
coefficients $u_k=[z^k](1+(n-i)z)^i(1-iz)^{n-i}$ satisfy $u_0=1$, $u_1=0$ and
$k\,u_k=-(k-1)(n-2i)\,u_{k-1}-(n+2-k)\,i\,(n-i)\,u_{k-2}$. In \eqref{eq:tailS} all terms of
the sum over $b$ contain the same radical: with $\phi=\lfloor k/2\rfloor$, $g=nM+d$ and
$y=d+V_+$,
\[
\sum_{b=1}^{\phi}\frac{S_{k,b}}{a_b}\,\mu^{(k-2b)/2}R^{2b-2}
=\frac{(g/n)^{(k-2\phi)/2}}{d^{\,k-2}\,n^{2\phi-1}}\ \sum_{b=1}^{\phi}S_{k,b}\,\frac{n!}{(n-b)!}\,n^{\phi-b}g^{\phi-b}(ny)^{b-1}.
\]
\item The lower bound for the surplus is rounded down to an integer number of ticks, and the
sum of the rounded bounds for the degrees $k=5,\dots,n$ is subtracted. The comparison
succeeds if the difference, the \emph{margin}, is positive.
\end{itemize}

\subsection*{Results}

\begin{proposition}\label{prop:certificate}
Let $12\le n\le199$. Then there is no competitor.
\end{proposition}

\begin{proof}
The computation described above succeeds for every $n$. It uses $1{,}279$ cells, which
cover all $138{,}500$ pairs $(n,V)$ with $V$ even and $2\le V\le V_{\max}$.
Table~\ref{tab:results} gives the number of cells and the smallest margin in four ranges of
$n$. The smallest margin overall is $202{,}671{,}549$ ticks, for $n=27$ and the cell
$2\le V\le8$; there the surplus is at least $14{,}334{,}179{,}630$ ticks and the tail at most
$14{,}131{,}508{,}081$ ticks.
\begin{table}[ht]
\centering
\begin{tabular}{crrrc}
\toprule
orders & cells & pairs $(n,V)$ & smallest margin (ticks) & attained at $(n,V_-,V_+)$\\
\midrule
$12$--$19$ & $191$ & $191$ & $2{,}810{,}728{,}345$ & $(17,62,62)$\\
$20$--$49$ & $188$ & $3{,}213$ & $202{,}671{,}549$ & $(27,2,8)$\\
$50$--$99$ & $300$ & $19{,}183$ & $2{,}926{,}577{,}969$ & $(96,2,38)$\\
$100$--$199$ & $600$ & $115{,}913$ & $548{,}142{,}880$ & $(185,2,106)$\\
\bottomrule
\end{tabular}
\caption{The computation for $12\le n\le199$.}\label{tab:results}
\end{table}

For $n=12,\dots,19$ the values of $V_{\max}$ are $26,30,32,36,40,68,72,78$, and the numbers
of profiles are $28,52,59,102,126,285,330,563$, in total $1{,}545$. Table~\ref{tab:eight}
gives the margins of the eight cells \eqref{eq:eight}, without and with the bound of
Proposition~\ref{prop:split}.
\begin{table}[ht]
\centering
\begin{tabular}{crr}
\toprule
$(n,V)$ & margin with \eqref{eq:tail} only & margin with \eqref{eq:tail} and Proposition~\ref{prop:split}\\
\midrule
$(12,22)$ & $-8{,}705{,}751{,}662$ & $96{,}971{,}947{,}520$\\
$(12,24)$ & $-58{,}567{,}261{,}564$ & $69{,}990{,}388{,}661$\\
$(12,26)$ & $-116{,}346{,}456{,}345$ & $38{,}249{,}618{,}259$\\
$(13,28)$ & $-7{,}628{,}087{,}767$ & $109{,}693{,}826{,}174$\\
$(13,30)$ & $-53{,}706{,}653{,}776$ & $85{,}650{,}722{,}657$\\
$(17,64)$ & $-33{,}865{,}425{,}558$ & $179{,}344{,}335{,}521$\\
$(17,66)$ & $-69{,}363{,}039{,}333$ & $168{,}697{,}010{,}360$\\
$(17,68)$ & $-112{,}416{,}439{,}517$ & $155{,}105{,}496{,}265$\\
\bottomrule
\end{tabular}
\caption{The eight cells \eqref{eq:eight}; margins in ticks.}\label{tab:eight}
\end{table}
By \eqref{eq:compare}, a positive margin gives $\per A>\tau\delta_n=T$ for every matrix in
the cell with the properties of a competitor that were used, so the cell contains no
competitor. The cells cover all possible values of $V$.
\end{proof}

A margin is a margin of the inequalities used, under the assumption that a competitor
exists. It is not an estimate of the difference between $\per U$ and $D_n$.

\section{Orders up to 8}\label{sec:small}

Let $3\le n\le8$. The comparison of the previous sections is too weak for these orders, but
the budget of Section~\ref{sec:budget} is strong. For $1\le k\le n-1$ let $z_k$ be the
largest even integer $s\ge0$ with $e^{\beta s}\le R_k$. These comparisons were decided in
exact rational arithmetic. By \eqref{eq:budget}, for a competitor the $k$ largest row costs
sum to at most $z_k$, and so do the $k$ largest column costs. The caps and the resulting
bound $V_{\max}$ of Corollary~\ref{cor:caps} are as follows.
\begin{center}
\begin{tabular}{cclc}
\toprule
$n$ & $D_n$ & $z_1,z_2,\dots,z_{n-1}$ & $V_{\max}$\\
\midrule
$3$ & $2$ & $0,\,0$ & $0$\\
$4$ & $9$ & $0,\,0,\,2$ & $0$\\
$5$ & $44$ & $2,\,2,\,2,\,6$ & $2$\\
$6$ & $265$ & $2,\,2,\,4,\,6,\,16$ & $2$\\
$7$ & $1854$ & $4,\,4,\,4,\,8,\,14,\,28$ & $4$\\
$8$ & $14833$ & $4,\,4,\,6,\,8,\,14,\,24,\,46$ & $16$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:smallstructure}
Let $3\le n\le8$ and let $U$ be a competitor. Then $n\ge5$, every entry of $U$ is at most
$2$, and one of the following holds.
\begin{itemize}
\item[(a)] Every row and every column of $U$ contains at most one entry $2$.
\item[(b)] $U$ or $U\T$ has exactly two entries $2$, and they lie in one row.
\end{itemize}
\end{lemma}

\begin{proof}
For $n=3$ and $n=4$ the table gives $V\le0$, a contradiction. For $n=5$ and $n=6$ it gives
$V=2$, so $U$ has exactly one entry $2$ and no larger entry; this is case (a). For $n=7$ we
have $V\le4$. An entry $3$ would cost $6$, so all entries are at most $2$ and there are at
most two entries $2$. If two of them share a line we are in case (b), otherwise in case (a).
For $n=8$ we have $z_1=z_2=4$. So every line has cost at most $4$ and all entries are at most
$2$. If some row has cost $4$, all other rows have cost $0$; then $U$ has exactly two entries
$2$, in one row, which is case (b). The same applies to columns. Otherwise every line has
cost at most $2$, which is case (a).
\end{proof}

\begin{lemma}[Exhaustive check]\label{lem:exhaustive}
Let $5\le n\le8$, and let $U\in Z(n,n-1)$ be a matrix with all entries at most $2$ and with
$E\ge1$ entries equal to $2$, satisfying (a) or (b) of Lemma~\ref{lem:smallstructure}. Then
$\per U>D_n$. The least permanents are the following.
\begin{center}
\begin{tabular}{ccccccccccc}
\toprule
 & & \multicolumn{8}{c}{case (a), by the number $E$ of entries $2$} & \\
\cmidrule(lr){3-10}
$n$ & $D_n$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & case (b)\\
\midrule
$5$ & $44$ & $48$ & $52$ & $56$ & $60$ & $64$ & & & & $48$\\
$6$ & $265$ & $278$ & $292$ & $304$ & $320$ & $335$ & $349$ & & & $288$\\
$7$ & $1854$ & $1916$ & $1980$ & $2040$ & $2108$ & $2174$ & $2256$ & $2344$ & & $1968$\\
$8$ & $14833$ & $15186$ & $15548$ & $15892$ & $16272$ & $16643$ & $17068$ & $17521$ & $18001$ & $15504$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
The proof is a computation in exact integer arithmetic.

\emph{Case (a).} The entries $2$ lie in distinct rows and distinct columns. Permute rows and
columns so that they are the cells $(i,i)$ with $i\le E$. A line that contains a $2$ has
exactly two zeros and every other line has exactly one zero, and no zero lies at a cell
$(i,i)$ with $i\le E$. Conversely every $(0,1)$-pattern of zeros with these properties gives a
matrix of case (a). All such patterns are generated row by row, and for each pattern the
permanent is computed exactly. For $n=8$ there are $32{,}259{,}875$ patterns.

\emph{Case (b).} Let the two entries $2$ be at $(1,1)$ and $(1,2)$. Row $1$ has three zeros,
say in columns $3,4,5$; these columns have no other zero. Columns $1$ and $2$ have two zeros
each, in four distinct rows other than row $1$, say rows $2,3$ and rows $4,5$. The remaining
$n-5$ rows and columns have one zero each, forming a permutation, which we place on the
diagonal. So $U$ is unique up to permutations of rows and columns, and its permanent is
computed directly.
\end{proof}

For $E=1$ the matrix of case (a) is unique up to permutations, and for these $n$ its
permanent equals $D_n+D_{n-2}+2D_{n-3}$. Lemmas~\ref{lem:smallstructure} and
\ref{lem:exhaustive} show that there is no competitor for $3\le n\le8$.

\section{Orders 9, 10 and 11}\label{sec:nineeleven}

\begin{theorem}\label{thm:nineeleven}
There is no competitor for $n=9$, $10$ and $11$.
\end{theorem}

The proof is computer-assisted and uses the capacity inequality in a different way. In this
section we state the tools and report the computations. The proofs of
Lemmas~\ref{lem:smallexcess} and \ref{lem:block} and the certificates are given in the
Lean development at \url{https://github.com/cosecantai/minc-24}.

Throughout, $U\in Z(n,n-1)$ is not a $(0,1)$-matrix. Its \emph{excess} $E$ is the sum of
$\max(u-1,0)$ over its entries $u$. The \emph{type} of a line is the list of its positive
entries, and a \emph{profile} is the multiset of the $n$ line types on one side.

\begin{lemma}[One-line bound]\label{lem:oneline}
Let $C$ be a nonnegative $n\times n$ matrix with all line sums $k>0$. Choose a line, with
entries $c_1,\dots,c_n$, and let $s_1\le s_2\le\dots\le s_{n-1}$ be the numbers of positive
entries of the other $n-1$ lines parallel to it. Then
\[
\per C\ \ge\ k^{n}\ \prod_{j=1}^{n}\Bigl(1-\frac{c_j}{k}\Bigr)^{1-c_j/k}\ \prod_{m=1}^{n-1}G\bigl(\min(m,\,s_{n-m})\bigr).
\]
\end{lemma}

\begin{proof}
This is Proposition~\ref{prop:capacity} for the matrix $C/k$ and one selected line, with
the refinement of Remark~\ref{rem:degree}: the variable of a parallel line with $s$ positive
entries has degree at most $s$, and the variables are removed in the order of increasing
$s$.
\end{proof}

\begin{lemma}[A heavy line]\label{lem:heavy}
Let $n\ge3$. If some line of $U$ has cost at least $n-1$, then $\per U>D_n$.
\end{lemma}

\begin{proof}
Let $v\ge d$ be the cost of the line. Keeping only the term $h=2$ in the proof of
Proposition~\ref{prop:gain} gives $\sum_i(1-b_i)\log(1-b_i)\ge-1+(d+v)/(2d^2)\ge-1+1/d$. By
\eqref{eq:capacity} with $k=1$, $\per U\ge d^{\,n}\delta_d\,e^{-1+1/d}=d\cdot d!\,e^{-1+1/d}$.
Since $e^{1/d}>1+1/d+1/(2d^2)$, this is larger than $(n!/e)(1+1/(2dn))$. For $n\ge4$ this
exceeds $n!/e+1/(n+1)\ge D_n$. For $n=3$ the bound is $4e^{-1/2}>2=D_3$.
\end{proof}

\begin{lemma}[Small excess]\label{lem:smallexcess}
For every $n$, if $1\le E\le4$ then $\per U>D_n$.
\end{lemma}

The proof of Lemma~\ref{lem:smallexcess} is a finite computation. In the matrix $J-U$,
remove every pair of a row and a column that meet in an entry $1$ and are otherwise zero.
What remains is one of finitely many \emph{cores}: $1$, $6$, $39$ and $389$ of them for
$E=1,2,3,4$. For each core, $\per U-D_n$ is a fixed integer combination of derangement
numbers $D_{t+j}$, where $t$ is the number of pairs removed, and the recurrence
$D_{s+1}=s\,(D_s+D_{s-1})$ shows that it is positive for every $t$.

\begin{lemma}[Block capacity bound]\label{lem:block}
Let $C$ be a nonnegative $n\times n$ matrix with all line sums $k>0$. Select $\varrho$ rows,
$1\le\varrho<n$, and put $p_{ij}=c_{ij}/k$ on them, $\varkappa_j=1-\sum_ip_{ij}$ and
$m=n-\varrho$. Let $\nu$ be a probability distribution on the injections $\phi$ of the
selected rows into the columns such that $\phi(i)=j$ has probability $p_{ij}$, and let
$w_\phi=\prod_ip_{i\phi(i)}$. Then
\[
\per C\ \ge\ k^{n}\,\frac{m!}{m^{m}}\ \prod_{j}\varkappa_j^{\,\varkappa_j}\ \prod_{\phi:\ \nu_\phi>0}\Bigl(\frac{w_\phi}{\nu_\phi}\Bigr)^{\nu_\phi}.
\]
\end{lemma}

For $\varrho=1$ this is Proposition~\ref{prop:capacity} for one row. The bound depends only on
the selected rows, so it can be checked on a block of rows without knowing the rest of the
matrix.

\subsection*{Screening}
By Lemma~\ref{lem:heavy} only finitely many line types can occur. For each profile and each
choice of the first line, the bound of Lemma~\ref{lem:oneline} is compared with $D_n$
exactly, as an inequality between integer powers of rational numbers. A profile
\emph{survives} if no choice of the first line gives a bound above $D_n$. The surviving
profiles are then excluded as in the following table.
\begin{center}
\begin{tabular}{crrrl}
\toprule
$n$ & $D_n$ & profiles & survivors & how the nonbinary survivors are excluded\\
\midrule
$9$ & $133496$ & $715$ & $19$ & Lemma~\ref{lem:smallexcess}; Lemma~\ref{lem:block} ($480$ signatures)\\
$10$ & $1334961$ & $8008$ & $32$ & enumeration for $E\le4$; Lemma~\ref{lem:block} ($503$ signatures)\\
$11$ & $14684570$ & $12376$ & $100$ & Lemma~\ref{lem:smallexcess}; Lemma~\ref{lem:block} ($2{,}658$ signatures)\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Blocks}
For $E\ge5$ every surviving profile contains one of a few small blocks of rows. For $n=9$
the blocks are a row with two entries $2$ together with a row with one entry $2$, or three
rows with one entry $2$ each. For $n=10$ they are two rows with two entries $2$ each, or
three rows with one entry $2$ each. For $n=11$ there are five blocks: two rows with two
entries $2$ each; a row with three entries $2$ and a row with one entry $2$; a row with one
entry $3$ and a row with one entry $2$; a row with two entries $2$ and two rows with one
entry $2$; and four rows with one entry $2$. A \emph{signature} is the list of the columns
of a block, up to permutations. For every signature the certificate supplies an explicit
rational distribution $\nu$, and Lemma~\ref{lem:block} gives a lower bound strictly above
$D_n$ whatever the other rows are. For $n=11$ the supplied distribution has only
approximately the right marginals; it is corrected by mixing with weight $1/10000$, at an
explicitly bounded cost. The smallest certified values of $\log(\per U/D_n)$ are at least
$0.0034$ for $n=9$, $0.0013$ for $n=10$ and $0.0019$ for $n=11$.

For $n=10$ and $1\le E\le4$ the certificate does not use Lemma~\ref{lem:smallexcess}. It
lists all $39{,}646$ signatures of the nonbinary rows and their $3{,}288$ completions; the
least permanents for $E=1,2,3,4$ are $1353502$, $1371072$, $1387728$ and $1403520$.

All comparisons use integers or exact rationals. Logarithms are enclosed in rational
intervals.

\begin{proof}[Proof of Theorems~\ref{thm:strict} and \ref{thm:main}]
There is no competitor for $3\le n\le8$ by Lemmas~\ref{lem:smallstructure} and
\ref{lem:exhaustive}, for $9\le n\le11$ by Theorem~\ref{thm:nineeleven}, for
$12\le n\le199$ by Proposition~\ref{prop:certificate}, and for $n\ge200$ by
Proposition~\ref{prop:large}. This is Theorem~\ref{thm:strict}, and
Theorem~\ref{thm:main} follows as explained in Section~\ref{sec:notation}.
\end{proof}

\section{Remarks and open problems}\label{sec:remarks}

\subsection*{The role of the computer}
For $n\ge200$ the proof is carried out by hand; the only numerical input is
Table~\ref{tab:stages}, which consists of fifteen explicit numbers. For $12\le n\le199$ the
proof consists of $1{,}279$ comparisons of rational numbers. The threshold $200$ is the
point from which the uniform estimates of Section~\ref{sec:large} close with simple
constants; we made no attempt to lower it. The orders $n\le11$ need separate arguments
because there the relative gap between $D_n$ and $n!\,((n-1)/n)^n$ is no longer small.

\subsection*{Where integrality is used}
The integrality of $U$ enters in four places: $V$ and the line costs are even integers,
which is what ends the contraction of Section~\ref{sec:large} at $V=0$; the integral gain of
Proposition~\ref{prop:gain}; the floors for the third and fourth moments in
Lemma~\ref{lem:floors}; and the bound of the absolute sum of a line of $X$ by its sum of
squares in Lemma~\ref{lem:opcap}.

\subsection*{Real matrices}
Let $A$ be a nonnegative real $n\times n$ matrix with all line sums $n-1$ and with a zero in
every row and in every column. Is $\per A\ge D_n$, with equality only for the matrices
$J-\Pi$? A positive answer would contain both Theorem~\ref{thm:main} and Conjecture 44 of
\cite{Min87}.

\subsection*{General line sums}
Conjecture 24 remains open for $3\le k\le n-2$ in general. A new difficulty appears already
for $k=n-2$: the set $\Lambda(n,k)$ then contains matrices with different permanents, so the
target is itself a minimum over a family.

\subsection*{Formal verification}
Theorem~\ref{thm:main} has been formally verified in Lean 4 \cite{dMU21} with the library
Mathlib \cite{Mat20}. The Lean development (version \texttt{v1.0}, directory
\texttt{structural-proof}) is available at \url{https://github.com/cosecantai/minc-24}. The numbers quoted in Sections~\ref{sec:large}, \ref{sec:finite}
and \ref{sec:small} are printed by its scripts \texttt{Table1.lean}, \texttt{Cells.lean} and
\texttt{SmallOrders.lean}.

\subsection*{Use of AI tools}
The proofs and computations for $n\ge9$ in this paper were obtained with cosecant.ai, an AI
research agent, which proposed the proof strategy and produced the arguments. The agent
cosecant.ai is a product of Coresource AI, Inc., with which the authors are affiliated.
Further AI assistance was used for the treatment of the orders $n\le8$, for the Lean
formalization, and in preparing the manuscript. The authors directed the research and take
full responsibility for the content of the paper.

\subsection*{Acknowledgments}
The authors extend special thanks to Luca Labardini, who was instrumental in the original
architecture of the AI research agent cosecant.ai.

\end{document}